\documentclass[11pt,letterpaper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\eps}{\varepsilon}

\title[The predictive Boolean lookahead hierarchy]{Nonstabilization of the Predictive Boolean Lookahead Hierarchy}
\author{Will Howe}
\email{howew@purdue.edu}
\author{Grant Huffman}
\email{huffma97@purdue.edu}
\author{Jensen Kohlmeyer}
\email{jenwin@purdue.edu}
\author{Liam Kruer}
\email{kruerl@purdue.edu}
\thanks{The authors acknowledge assistance from OpenAI Codex in mathematical exploration, checking, and manuscript preparation.}
\date{November 7, 2026}

\newcommand{\BoolLL}{\mathsf{BoolLL}}
\newcommand{\OrdLL}{\mathsf{LL}}
\newcommand{\First}{\operatorname{First}}
\newcommand{\fail}{\bot}
\newcommand{\bits}{\{a,b\}}
\allowdisplaybreaks[1]
\begin{document}
\begin{abstract}
We study the hierarchy of languages generated by predictive Boolean
$\mathrm{LL}(k)$ grammars. The model uses a deterministic recursive-descent
table, strongly non-left-recursive rules, and at least one positive conjunct
per rule. For every integer $r\geq1$, we construct a language over a fixed
eight-letter alphabet that has an ordinary $\mathrm{LL}(r+r2^r+2)$ grammar
and establish that it has no predictive Boolean $\mathrm{LL}(r)$ grammar.
The construction asks for a specified token in a uniquely decodable word.
The lower bound represents parsing on a long unary prefix by finitely many
forward-moving endpoint streams and a finite Boolean recurrence. Random
binary blocks followed by homogeneous blocks separate streams with a
persistent timing error from streams having an exact finite-state potential.
A bounded-lookahead argument hides a token-count change from each remaining
stream. An encoding of the resulting independent queries is then shorter
than their arbitrary binary payload. This gives nonstabilization under the
stated predictive convention. The conclusion is for the stated parser model, including positive-conjunct
and strong non-left-recursion requirements. Path-dependent tables satisfying
these requirements give the same language families.
\end{abstract}
\maketitle

\section{Introduction}

Boolean grammars extend context-free grammars by allowing conjunction and
negation in grammar rules. Their language semantics is independent of any
particular parser. Okhotin's recursive-descent construction identifies a
predictive subclass for which a bounded initial segment of the unread input
selects the rule to be used \cite{Okhotin2007Parser}.

Problem 8 in Okhotin's list asks whether the corresponding hierarchy
eventually stabilizes \cite{Okhotin2007Problems,Okhotin2010Update}. The
question concerns language families. A language lower bound must exclude
every grammar for that language with the smaller lookahead.
The lower bound below quantifies over every predictive Boolean grammar with
that lookahead and the premises in Section~\ref{sec:model}.

Let $\BoolLL(k)$ denote the family defined in Section~\ref{sec:model},
and let $\OrdLL(k)$ denote the ordinary context-free $\mathrm{LL}(k)$
family. Throughout the paper, lookahead counts raw terminal symbols. A
short unread suffix is distinguished from a longer suffix with the same
initial symbols.

\begin{theorem}\label{thm:main}
For every integer $r\geq1$ there is a language $L_r$ over the alphabet
$\{a,b,c,d,e,p,x,y\}$ such that
\begin{equation}\label{eq:main}
 L_r\in\OrdLL(r+r2^r+2)\setminus\BoolLL(r).
\end{equation}
Consequently, there is no integer $k_0\geq1$ for which
$\BoolLL(k)=\BoolLL(k_0)$ for every $k\geq k_0$.
\end{theorem}

The proof uses the operational structure of the predictive parser. A long
unary prefix gives each successful long return a single source endpoint.
The other conjuncts test that endpoint, while fixed suffix procedures move
it forward. This produces a finite collection of numerical streams. Their
number may depend arbitrarily on the hypothetical grammar.

We construct enough independent changes of token count to hide one mode
coordinate from each stream. At common query times, the parser would then
recover an arbitrary array of binary strings from fewer bits than the
array contains. The argument permits the very large input lengths needed
for successive calibrations by storing only equality information about
remote endpoints.

For linear conjunctive grammars, Olkhovsky and Okhotin proved a collapse to
lookahead one \cite{OlkhovskyOkhotin2021}. The present witness has a
nonlinear production, and its lower bound addresses the full predictive
Boolean family. Theorem~\ref{thm:main} proves eventual nonstabilization for the explicit
predictive convention used here. The relation between this convention and
the short problem statement is discussed in Section~\ref{sec:scope}.

\section{The predictive model}\label{sec:model}

A Boolean grammar is a tuple $G=(\Sigma,V,P,S)$ with finite terminal
alphabet $\Sigma$, finite nonterminal set $V$, start symbol $S$, and rules
\begin{equation}\label{eq:rule}
 A\longrightarrow
 \alpha_1\mathbin{\&}\cdots\mathbin{\&}\alpha_m
 \mathbin{\&}\neg\beta_1\mathbin{\&}\cdots\mathbin{\&}\neg\beta_t,
 \qquad m\geq1,\quad t\geq0.
\end{equation}
Every $\alpha_i$ and $\beta_j$ is a finite word in $\Sigma\cup V$.
The language of a rule is the intersection of its positive-conjunct
languages and the complements of its negative-conjunct languages.
The language of a nonterminal is the union of its rule languages.
We use the strongly unique language-equation semantics. The hypotheses
below are the hypotheses of the predictive recursive-descent
construction \cite{Okhotin2004Parser,Okhotin2007Parser}.

Write $G^+$ for the positive transform obtained by deleting all negative
conjuncts. A \emph{signed occurrence} of $B$ in a rule of $A$ is an occurrence
in either a positive or a negative conjunct. If that conjunct has body
$\gamma B\delta$, its prefix is $\gamma$ and its suffix is $\delta$.
The \emph{zero-consumption graph} has an edge $A\to B$ for each such
occurrence with $\eps\in L_{G^+}(\gamma)$.

\begin{definition}
A grammar is \emph{strongly non-left-recursive} if its zero-consumption
graph is acyclic. A syntactic follower of an occurrence is obtained by
concatenating the suffixes on a signed path from the start symbol to that
occurrence, in reverse path order.
\end{definition}

For a word $w$, let $\First_k(w)$ be its first $k$ symbols, or all of $w$
when $|w|<k$. A \emph{predictive table} is a partial function
\[
 T\colon V\times\Sigma^{\leq k}\longrightarrow P.
\]
It is valid if, for every rule $A\to\varphi$, every signed occurrence of
$A$ with syntactic follower $\eta$, and every
$u\in L_G(\varphi)L_G(\eta)$, the entry
$T(A,\First_k(u))$ is that rule.

The parser for a nonterminal selects this entry from the unread suffix.
An absent entry fails. A selected rule executes its first positive
conjunct and records the returned endpoint. Each remaining positive
conjunct must return that same endpoint from the same starting position.
Each negative conjunct must fail or return a different endpoint.
The call succeeds exactly when these tests hold, and then returns the
recorded endpoint. A sequence is parsed by executing its factors from
left to right. The start call accepts exactly when it succeeds at the end
of the input.

Strong non-left-recursion guarantees termination on finite inputs,
including inputs outside an occurrence's syntactic follower domain.
A successful operational return consumes a word in the corresponding
language of $G^+$. On legal followers, the table construction gives
correct recognition of the Boolean language. These facts follow from
the recursive-descent soundness and termination argument
\cite[Sections~4--5]{Okhotin2004Parser}. We will also use their elementary operational
content. Any chain of calls whose preceding successful factors consume
zero symbols follows the acyclic zero-consumption graph. Every other
edge advances the input pointer.

\begin{definition}
The family $\BoolLL(k)$ consists of languages of strongly
non-left-recursive Boolean grammars of the form~\eqref{eq:rule} admitting
a valid predictive table with lookahead $k$.
\end{definition}

The positive-conjunct premise is part of this definition. A purely
negative rule has no positive endpoint for the stated parser to return.
Appendix~\ref{app:tables} treats the path-dependent version of the table
condition in the original problem statement.

\section{The token language}\label{sec:witness}

Fix $r\geq1$ and put
\[
 J=r+r2^r,\qquad k=J+2.
\]
Define
\begin{equation}\label{eq:code}
 C_J=\{a,b,e,x,y,b^{J+1}d\}
 \ \cup\ 
 \{ab^jdve:0\leq j\leq J,\ v\in\{x,y\}^*\}.
\end{equation}
Members of $C_J$ are called tokens. A token in the second set is a long
$a$-token. Define
\begin{equation}\label{eq:witness}
 L_r=\{p^ncw:n\geq1,\ w\in C_J^*,\text{ the $n$th token of $w$ is }a\}.
\end{equation}
In particular, the queried token must exist.

\begin{lemma}\label{lem:code}
Every word in $C_J^*$ has a unique tokenization. At the beginning of a
token, $k$ symbols of raw lookahead determine its kind. There is an ordinary
$\mathrm{LL}(k)$ grammar for $L_r$.
\end{lemma}

\begin{proof}
If the remaining word begins with $ab^jd$ for $0\leq j\leq J$, then the
first token must be a long $a$-token. A singleton $a$ would leave at most
$J$ consecutive $b$'s before the first $d$, which no subsequent token
could absorb. Conversely, a long $a$-token has exactly such a prefix.
Its $\{x,y\}^*e$ tail is deterministic.

At a $b$-position, the token $b^{J+1}d$ is forced precisely when that
prefix is present. Taking an initial singleton $b$ would again leave too
few $b$'s to absorb the $d$. All other starts use a singleton. Induction
over the successive tokens proves uniqueness. Each decision uses at most
$J+2$ raw symbols and remains valid with any follower in $C_J^*$.

More explicitly, let $T$ generate one token by the rules
\[
\begin{split}
 T&\to a\mid b\mid e\mid x\mid y\mid b^{J+1}d
       \mid ab^jdVe\quad(0\leq j\leq J),\\
 V&\to xV\mid yV\mid\eps.
\end{split}
\]
The alternatives of $V$ are distinguished by the next symbol, since
its follower is $e$. Let $R$ be a deterministic right-linear grammar
for the regular language $C_J^*$.
Use
\begin{equation}\label{eq:uppergrammar}
 S\to pBaR,\qquad B\to pBT\mid c.
\end{equation}
The $B$-recursion matches the first $n-1$ tokens after $c$, and the literal
$a$ matches the $n$th. A literal $a$ cannot instead be the first symbol of
a long token, since its remainder would not belong to $C_J^*$. The
alternatives of $B$ have different first symbols. The described grammar
for $T$ is $\mathrm{LL}(k)$ on its followers, and $R$ is needed only with
the end of input as follower. Thus~\eqref{eq:uppergrammar} has the
required predictive grammar.
\end{proof}

We henceforth assume, for a contradiction, that a grammar $G$ in the
model of Section~\ref{sec:model} recognizes $L_r$ with lookahead $r$.
All constants may depend on $G$. The alphabet, $r$, and the language
in~\eqref{eq:witness} remain fixed.

\section{Endpoint locality and unary-prefix structure}\label{sec:streams}

For a nonterminal or fixed sequence $\alpha$, write
$\mathcal P_\alpha(w)$ for the length consumed by its actual parser on
$w$, with value $\fail$ on failure. A successful length is always
nonnegative. A suffix procedure therefore induces a partial extensive
map on positions, meaning that an output position is at least the
input position.

\begin{lemma}[Exact endpoint locality]\label{lem:local}
If $\First_{\ell+r}(w)=\First_{\ell+r}(w')$, then
\[
 \mathcal P_\alpha(w)=\ell
 \quad\Longleftrightarrow\quad
 \mathcal P_\alpha(w')=\ell
\]
for every fixed sequence $\alpha$ and every $\ell\geq0$.
\end{lemma}

\begin{proof}
First treat nonterminals, by induction on $\ell$ and then by a
topological ordering of the zero-consumption graph, with dependencies
before dependents. Rule selection uses the same $r$-prefix on both
inputs. A sequence returns exactly $\ell$ precisely when its factors
return lengths $\ell_1,\ldots,\ell_s\geq0$ summing to $\ell$.
For a factor beginning at offset $u$, its required prefix has length
at most $u+\ell_i+r\leq\ell+r$.

A child of length less than $\ell$ is covered by the first induction.
A child of length $\ell$ begins after a zero-length prefix. If that
prefix can succeed, it is nullable in $G^+$, so the relevant dependency
decreases the topological rank. Otherwise that factorization cannot
contribute on either input. This also treats $\ell=0$.

The selected rule succeeds at length $\ell$ exactly when all positive
sequences succeed at that length and no negative sequence succeeds at
that length. These conditions are preserved by the induction. The
sequence assertion follows from the same factorization criterion.
Equality of truncated prefixes also preserves a short end-of-input
window, so the argument includes finite suffixes of length less than
$\ell+r$.
\end{proof}

A failing call can inspect an arbitrarily long prefix. In particular,
a negative branch may run far beyond the eventual positive endpoint.
Returning at a specified endpoint is local in the stated sense.

\subsection{The fixed positive skeleton}

Fix a terminal $u$ and consider inputs $u^nw$. On the infinite stream
$u^\omega$, follow the first positive conjunct at every call and omit
all other tests. Each resulting skeleton has one of three types. It
returns after a fixed finite length, fails after a finite computation,
or continues indefinitely. There is a constant $n_0$ such that every
finite skeleton has completed before the last $r$ symbols of $u^n$
whenever $n\geq n_0$.

An actual successful call has the same first-positive execution as its
skeleton. Consequently, for $n\geq n_0$ a finite returning type can only
return its fixed short length. A finite failing type cannot succeed.
An indefinitely continuing type can succeed only with an endpoint
within the last $r-1$ symbols of $u^n$ or within $w$.

Measure a long endpoint relative to the beginning of $w$. It then lies in
\begin{equation}\label{eq:range}
 \{-r+1,-r+2,\ldots,|w|\}.
\end{equation}
For each nonterminal $A$, let $F_A(n;w)$ record failure, a short
successful return, or this long endpoint.

\begin{lemma}[Finite source representation]\label{lem:representation}
For the fixed grammar and unary terminal $u$, there are integers
$H\geq1$, $P\geq0$, and $D\geq0$ with the following properties.
\begin{enumerate}
\item Long successful returns are obtained from $P$ potential endpoint
streams. Each stream, on its residue class of outer indices $n$,
iterates one fixed suffix procedure $\Gamma_i$. One iteration increases
$n$ by $H$.
\item Each stream is nondecreasing while it moves. A zero step is
stationary thereafter, and failure of the potential procedure is
permanent. Actual success agrees with the potential endpoint whenever
the relevant guards hold.
\item All success flags satisfy a deterministic finite Boolean recurrence.
At outer index $n$, it uses a fixed finite list of suffix procedures
evaluated at potential stream positions with indices in a window of
width $D$ about $n$.
\item Apart from these procedure evaluations, the numerical tests are
equalities of endpoints and comparison with the final endpoint.
The recurrence creates no procedure address by combining two endpoints.
\end{enumerate}
The constants and procedure lists are independent of $w$.
\end{lemma}

\begin{proof}
For a signed sequence in a selected rule, traverse the factors until
the first indefinitely continuing skeleton. Every earlier successful
factor has a fixed short length. Their total is a grammar-bounded delay
$\delta$. If there is a finite failure first, the sequence fails. If
there is no long factor, its only possible successful length is fixed.
Otherwise its endpoint is
\[
 h\bigl(F_B(n-\delta;w)\bigr),
\]
where $B$ is the first long factor and $h$ is the actual parser for the
remaining fixed sequence. This is a partial extensive map independent
of $n$. Earlier short success flags and all signed tests remain as
Boolean conditions.

For the first positive sequence of a long nonterminal $A$, this gives
one designated source $B(A)$, one delay $\delta_A$, and one suffix map
$h_A$. Inaccessible and permanently failing sources can be removed.
Every remaining component of this finite functional graph contains a
cycle. A cycle of total delay zero would be a cycle in the original
zero-consumption graph, so every cycle has positive total delay.

Choose $H$ to be a common multiple of all cycle delays, taking $H=1$
when there are no cycles. Following a cycle until the outer index has
decreased by $H$ expresses its endpoint as one fixed composition of
suffix procedures applied to its earlier endpoint. For every cycle
node and every outer residue modulo $H$, choose a fixed sufficiently
large initial index. Seed the potential stream by the actual endpoint
there, and iterate that composition in the forward direction. An
actual success always agrees with its potential stream. An actual
guard failure can suppress a value but cannot change the potential
trajectory or introduce a new endpoint source.

Unroll the bounded paths from off-cycle nodes to their cycles. Compose
their suffix procedures with the fixed procedures already needed for
the signed sequences. This produces a finite list of maps evaluated
only at cycle positions at finitely shifted times. The identity map
may be included in the list.

Zero-delay conditions are evaluated in the topological order of the
zero-consumption graph. All other delays are bounded. Positive
conjuncts compare returned endpoints for equality, and negative
conjuncts test inequality or failure. Short-long comparisons have a
fixed result beyond an enlarged threshold. The resulting finite
recurrence has the claimed form.
\end{proof}

\begin{lemma}[Uniform leading-block periodicity]\label{lem:periodicity}
There are constants $d,d_0\geq0$ and $q\geq1$ such that the complete
operational endpoint vector on $u^mw$ is periodic in $m$ with period
$q$ whenever $m\geq d|w|+d_0$. Long endpoints are measured relative to
$w$, and short endpoints by their consumed lengths. The assertion also
holds for any fixed finite list of suffix procedures.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:representation}. On a fixed cycle residue, actual
successful long endpoints are nondecreasing in the finite
set~\eqref{eq:range}. If an actual cycle value fails, the cycle formula
forces every later value on that residue to fail. There are therefore
$O(|w|+1)$ changes among all cycle residues, including their transitions
to failure.

During an interval with no such change, off-cycle potential values are
periodic with period $H$ after a fixed delay margin. They are fixed
functions of the cycle values. The remaining state consists of finitely
many success bits in a bounded memory window and the current residue.
Its number of possibilities is bounded by a grammar-dependent constant
$M_0$. An interval without a cycle change longer than the delay margin
plus $M_0+1$ contains two identical full normalized states. The
deterministic recurrence then repeats forever. Thus either periodicity
has already begun, or another cycle change occurs within a bounded
number of steps. Since the number of changes is $O(|w|+1)$, the
transient is linear in $|w|$.

The eventual period is at most $M_0$. Taking a common multiple of the
integers from $1$ to $M_0$ gives a period independent of $w$. A fixed
suffix procedure is handled by adding a new one-rule wrapper, with no
incoming dependencies, or directly by the sequence formula in the
preceding proof. A finite list changes only the constants.
\end{proof}

We apply Lemma~\ref{lem:representation} to the unary terminal $p$.
Positions will be measured from the beginning of the token word after
the separator $c$. This changes the fixed offsets by one and has no
effect on any conclusion. The number of streams is denoted by $P$.
If $P=0$, sufficiently long accepted words would have no long start
endpoint, already contradicting~\eqref{eq:witness}. Hence $P\geq1$.

\section{Calibration of endpoint streams}\label{sec:calibration}

A potential stream iterates a fixed actual suffix procedure $\Gamma$.
We now examine its positive steps on an infinite binary input.
This examination concerns the potential trajectory. Actual signed
guards will be retained separately in the final Boolean simulation.

\subsection{A finite-state additive process}

For a fixed infinite word, a finite return of length $\ell$ means a
return forced by its prefix of length $\ell+r$. Such a return is
well-defined by Lemma~\ref{lem:local}. A zero return is stationary.
An input admitting no finite return is sent to a cemetery outcome.

\begin{lemma}\label{lem:markov}
On independent fair binary letters, the successive $r$-windows at
positive cutoffs, together with the consumed lengths, form a finite-state
Markov additive process, with possible absorption at failure or
stationarity. Its state space is a subset of $\bits^r$.
\end{lemma}

\begin{proof}
At a current cutoff $j$, the known window is the next $r$ symbols.
The event that the next length is $\ell$ is determined by the input
through position $j+\ell+r$. Consequently the new cutoff plus its
window is a stopping boundary for revealing letters. Bits beyond that
boundary are fresh and independent. Conditional on the current window,
the distribution of the next window and length is therefore independent
of the earlier trajectory. Overlapping windows when $\ell<r$ simply
retain their already known letters. Zero returns and the absence of any
finite return give the stated absorbing outcomes.
\end{proof}

\begin{lemma}[Drift or an exact potential]\label{lem:drift}
Fix the positive integer $H$ from Lemma~\ref{lem:representation}.
In a closed irreducible moving class of the process in
Lemma~\ref{lem:markov}, exactly one of the following applicable
descriptions holds.
\begin{enumerate}
\item The mean progress per step is $\mu\ne H$, possibly $\mu=\infty$.
If $T_N$ is the first step crossing raw position $N$, then
$T_N/N\to1/\mu$, with $1/\infty=0$.
\item The mean is $H$, and for every $0<\eta<1/8$,
\begin{equation}\label{eq:anticoncentration}
 \Pr\bigl(|HT_N-N|\leq N^{2\eta}\bigr)\longrightarrow0.
\end{equation}
\item There is a function $\phi$ on the class such that every possible
step from $q$ to $q'$ has positive finite length
\begin{equation}\label{eq:potential}
 \ell=H+\phi(q')-\phi(q).
\end{equation}
This formula and positive finite returns hold on every binary
continuation from the class.
\end{enumerate}
For a fixed procedure, there is at most one class of the third kind,
and it contains the window $b^r$.
\end{lemma}

\begin{proof}
Successive returns to a fixed state form independent excursions.
Their number of steps has finite mean. The strong law for excursion
rewards gives a limiting mean raw progress $\mu$ per step. Truncating
the nonnegative rewards proves divergence of the average when their
mean is infinite. Positivity then gives the assertion about crossing
times in the first case.

Suppose $\mu=H$. Regard different possible lengths on one transition as
different edges. If two closed walks have different average lengths,
repeat them to obtain two return paths having the same number $h$ of
steps but distinct total raw lengths. Each path has positive
probability. Sample in blocks of $h$ steps in an appropriate residue of
the chain's period. The resulting finite chain is irreducible on its
cyclic component. With probability tending to one, a positive fraction
of the first $t$ blocks are one of the two selected return paths.

Condition on the coarser trajectory which identifies the union of those
two paths, and on every other block. Their remaining choices are
independent Bernoulli variables with a fixed parameter in $(0,1)$.
They have the same initial state, final state, and duration, so choosing
one does not change the distribution of the subsequent coarser path.
The raw position is a fixed term plus a nonzero integer multiple of
their sum. The largest atom of that sum is $O(t^{-1/2})$, by the
binomial coefficient estimate. Thus the position at time $t$ has
vanishing probability of lying in any interval of length $o(\sqrt t)$.

To pass to crossing times, take $t=\lfloor N/H\rfloor$ and a window of
$O(N^{2\eta})$ steps about $t$. The expected total progress in this
window is $O(N^{2\eta})$, uniformly over its starting state. By Markov's
inequality it exceeds $N^{3\eta}$ with probability tending to zero.
A crossing within the window would therefore place the position at
time $t$ within $O(N^{3\eta})$ of $N$, except on that exceptional event.
Since $3\eta<1/2$, the preceding anti-concentration bound proves
\eqref{eq:anticoncentration}.

If all closed walks have the same average, their average is $\mu$.
The sum of $\ell-\mu$ on each closed walk is zero. Path integration
therefore defines a potential with
$\ell=\mu+\phi(q')-\phi(q)$. For $\mu=H$ this is
\eqref{eq:potential}. The finite potential range bounds all step
lengths. If some binary continuation had no positive return by this
bound, locality would give a positive-probability finite cylinder with
the same property, contradicting closed almost-sure survival. Hence
the formula is valid on every continuation.

Continuing with $b$ forever eventually places every positive moving
trajectory in state $b^r$. Closedness keeps this state in the class.
Two different closed classes are disjoint, so there is at most one
exact class for the procedure.
\end{proof}

\subsection{Passing from random input to a homogeneous block}

We will use a block $Xb^R$, where $X$ is binary of length $N$ and
$R=N^2$. The next lemma prevents an altered return near the join from
having an uncontrolled intermediate length.

\begin{lemma}[Join bound]\label{lem:join}
Let an actual successful fixed-sequence call start at position $j\leq N$
of an input whose interval $[N,N+R)$ consists of $b$'s. There is a
grammar-dependent constant $C$ such that its endpoint either lies
within $r$ positions of $N+R$ or later, or lies at most
$C(N-j+1)$ positions beyond $N$.
\end{lemma}

\begin{proof}
Keep the successful first-positive parse forest of the call. At the
first logical crossing of $N$, its pending stack consists of siblings
along an active ancestor path and a fixed number of remaining top-level
factors. Every path edge with a positive preceding consumption advances
by at least one symbol, so there are at most $N-j$ such edges before
the join. Consecutive zero-prefix edges follow the acyclic
zero-consumption graph and have bounded length. The pending stack
therefore has $O(N-j+1)$ entries.

If the endpoint is at most $N+R-r$, each remaining entry of this
successful forest finishes on homogeneous input with its full
lookahead still in the $b$-block. Its first-positive computation on
$b^\omega$ must then have the same finite length. There are finitely
many types of pending factors, and their finite homogeneous return
lengths have a fixed maximum. Summing these lengths proves the bound.
The fixed number of factors in the original sequence changes only $C$.
\end{proof}

For finite mean progress, the last random cutoff before a specified
raw position has tight undershoot. Indeed, for $A\geq1$ the chance of an
undershoot exceeding $A$ is bounded by
\begin{equation}\label{eq:undershoot}
 \sum_{h\geq A}\max_q\Pr_q(\ell>h).
\end{equation}
Every raw cutoff position is visited at most once, and the Markov
property applies there. There are finitely many states and their
lengths have finite means, so the right side tends to zero.

\begin{lemma}[Uniform calibration]\label{lem:calibration}
Fix finitely many stream procedures and finitely many possible finite
preludes to a new binary block. Fix an entering clock discrepancy bound
$B$, a bound $L$ on all later raw input, and a constant $d_*>0$.
One can choose arbitrarily large $N$ and a common binary word $X$ of
length $N$ such that, after $Xb^{N^2}$, every stream and prelude has one
of the following descriptions, uniformly in the later input.
\begin{enumerate}
\item It is dead or stationary by all relevant final query times.
\item It has entered its exact class from Lemma~\ref{lem:drift}. Its
clock discrepancy changes by a bounded amount independent of $N$.
Its deep homogeneous cutoffs are spaced by $H$, and their phase is
determined before the later input.
\item At the final query times it is still deep in this homogeneous
block, at an affine position on each outer residue. Its unread
homogeneous length exceeds $d_*(L+1)$.
\end{enumerate}
The final queries may range over a prescribed interval after the
nominal end of the block, provided its total length and its clock
offset are bounded by $L+B$.
\end{lemma}

\begin{proof}
Couple all finite words $Xb^{N^2}v$ to the same infinite independent
binary reference with prefix $X$. Every reference cutoff at most
$N-r$ is reproduced on all these words by
Lemma~\ref{lem:local}. A first changed successful return must end past
$N-r$. A reference zero step before that position remains stationary.
Conditional on eventual absorption, its time and last finite position
are tight. Conditional on survival, the entry into one of the finitely
many closed moving classes is also tight. Choose fixed bounds for
these quantities with an arbitrarily small exceptional probability.

In a finite-mean class, \eqref{eq:undershoot} places the last cutoff
before $N-r$ within a fixed distance of it, outside an arbitrarily
small exceptional event. Only finitely many binary fragments can lie
between that cutoff and $N$. On each fragment followed by $b^\omega$,
a finite homogeneous return has a fixed length. Locality and
Lemma~\ref{lem:join} show that the altered trajectory either enters
deep homogeneous input at position $N+O(1)$ or jumps near its far end.
There are at most $r-1$ additional positive starts immediately before
the join.

In the infinite-mean and absorbed-reference cases,
Lemma~\ref{lem:join} gives entry no farther than $O(N+1)$ into the
homogeneous block, or a jump to its far end. The entry clock is
$o(N)$ in the infinite-mean case and bounded on the retained absorbed
event. These bounds also apply to an initial seed procedure with a
fixed prefix.

On deep $b$ input, the fixed procedure has one homogeneous skeleton.
It either has one finite positive step length $h$, returns zero,
fails, or can return on a finite word only near the end of the block.
A jump near the end occurs at clock $O(N)$ and is far ahead of the
nominal clock $N+N^2$. There are at most $L+O(1)$ subsequent strict
position increases before failure or stationarity.

For a finite positive homogeneous step, $h>H$ also makes the stream
far ahead, while $h<H$ leaves a positive fraction of the $N^2$ block
unread at the final queries. If $h=H$, the discrepancy at the random
join persists. Wrong mean creates an order-$N$ discrepancy.
Equation~\eqref{eq:anticoncentration} makes a mean-$H$ nonexact class
miss a window of width $N^{2\eta}$ with probability tending to one.
An absorbed or infinite-mean reference is ahead by order $N$ on the
retained event. Choose $N^{2\eta}$ much larger than any required
multiple of $L+B$.

The remaining case is an exact class. All its binary steps are bounded
and obey~\eqref{eq:potential}, including the continuation into the
$b$-block. The bounded entrance data and finite potential range bound
its discrepancy independently of $N$. Its homogeneous phase is known
from the common prefix. This gives the second description.

All statements about the finite continuation followed from locality
or the early-return versus far-jump dichotomy, and hence are uniform
in $v$. Choose the exceptional probability smaller than the reciprocal
of the finite number of procedure-prelude pairs. A union bound gives
one reference prefix $X$ that works for all pairs. Increasing $N$
gives the required unread length and query margins.
\end{proof}

\section{A hidden change of token count}\label{sec:blind}

We next use the bound on the number of possible lookahead windows.
It is independent of the range of the potential in
Lemma~\ref{lem:drift}.

\begin{lemma}[A common cutoff]\label{lem:blind}
Suppose a stream is in an exact class. After a fixed common prefix,
there are two binary continuations differing at one position $s$,
one containing $a$ there and one containing $b$, for which the stream
reaches the same cutoff $j_*$ at the same outer time. Moreover,
\[
 1\leq j_*-s\leq r2^r+1.
\]
A marker may be placed at position $j_*+r$, followed by any common
suffix, without changing this common cutoff.
\end{lemma}

\begin{proof}
Fix the seed and write the cutoff after $t$ steps as
\begin{equation}\label{eq:cutoff}
 j_t=Ht+c_0+\phi(q_t).
\end{equation}
Take the continuation after the seed to consist entirely of $b$'s,
and choose $t$ large enough that the positions considered below are
past the seed. Then $q_t=b^r$ and
$j_*=Ht+c_0+\phi(b^r)$.

For each state $q$ of the exact class, the candidate endpoint
$Ht+c_0+\phi(q)$ has an $r$-symbol window. There are at most $2^r$
states, so these windows cover at most $r2^r$ raw positions. Among
the $r2^r+1$ positions immediately preceding $j_*$, choose $s$ outside
all candidate windows. Change only position $s$ from $b$ to $a$.

The changed continuation still has positive exact-class steps by
Lemma~\ref{lem:drift}, and still satisfies~\eqref{eq:cutoff} with
the same $c_0$. Every candidate endpoint has unchanged window $b^r$.
Its state must therefore be $b^r$, giving the same endpoint $j_*$
at step $t$.

All earlier cutoffs are at most $j_*$. Inserting a marker at
$j_*+r$ changes none of their consumed prefixes and following
$r$-windows. Lemma~\ref{lem:local}, applied successively, preserves
every cutoff up to $j_*$. The remaining raw suffix is the same in
the two inputs, so the potential trajectories from this cutoff onward
are identical.
\end{proof}

\begin{lemma}[Token-count change]\label{lem:trap}
In Lemma~\ref{lem:blind}, place $d$ at $j_*+r$ and then append
$x^v e$. By choosing $v\geq0$, the $b$-signal version can have any
prescribed positive number $W$ more tokens than the $a$-signal version.
Both versions have the same raw length.
\end{lemma}

\begin{proof}
Put $B=j_*-s$. The number of $b$'s between the signal and $d$ is
\[
 j=B+r-1\leq r2^r+r=J.
\]
Choose the common leading homogeneous segment long enough to contain
at least $J+1$ consecutive $b$'s before $d$. In the $b$-signal version,
the last $J+1$ of these and the marker form the special token
$b^{J+1}d$. The following $x^ve$ contributes $v+1$ singleton tokens.
In the $a$-signal version, the signal and $b^jdx^ve$ form one long
token.

If the common binary segment before $d$ has length $\ell$, these
portions contribute respectively
\[
 \ell-J+v+1\quad\hbox{and}\quad \ell-j
\]
tokens. Their difference is $v+1-(J-j)$. Taking
$v=W+J-j-1$ makes the difference $W$ and gives $v\geq0$.
\end{proof}

\section{Simultaneous modes}\label{sec:modes}

We construct a finite family of words on which each stream loses
one independently chosen coordinate. The family depends on the
alleged grammar $G$, while its words are all words in the fixed code
language~\eqref{eq:code}.

Choose a power of two $M=2^m$ and put
\begin{equation}\label{eq:parameters}
 Q=M^2,\qquad \Lambda=M^PQ,\qquad
 \theta=(\theta_1,\ldots,\theta_P)\in\{0,\ldots,M-1\}^P.
\end{equation}
The payload $z\in\bits^\Lambda$ is arbitrary. It is partitioned into
$M^P$ successive blocks of length $Q$. Define
\[
 I(\theta)=\sum_{i=1}^P\theta_iM^{i-1}.
\]
Stream $i$ owns a consecutive group of $m$ signal positions, one for
each binary digit of $\theta_i$. The signal for digit $b$, where
$0\leq b<m$, is given token-count weight
\begin{equation}\label{eq:weight}
 W_{i,b}=QM^{i-1}2^b.
\end{equation}
Signal $a$ represents a digit one and reduces the token count by
$W_{i,b}$ relative to signal $b$.

\subsection{Choosing the raw blocks}

Before each signal place a calibration block $Xb^{N^2}$ as in
Lemma~\ref{lem:calibration}. Beyond its nominal end, reserve a
homogeneous margin and place the signal and marker from
Lemma~\ref{lem:blind}. The margin is chosen large enough that all
candidate windows lie after the preceding fixed cutoff and that the
special token containing $d$ lies wholly in this margin and its
trap. This is possible because $G$ and its potential ranges are fixed.

For a stream in an exact class, take the first suitable cutoff in
the margin. Its position depends on its phase modulo $H$ and varies
by at most $H$. Compensating singleton $b$'s after $e$ make the total
raw trap length and its all-$b$ token count independent of that phase.
Use a predetermined placement when the stream is already excluded
or stationary. Lemma~\ref{lem:trap} assigns the required weight
in~\eqref{eq:weight} in either placement.

All trap lengths and margins are fixed before any calibration sizes
are chosen. The possible local inputs between a safe cutoff at the
end of one calibration and the next binary block form a finite set.
Indeed, an exact stream has a cutoff within $H+r$ positions of the
nominal homogeneous end, with lookahead entirely before the next
signal. The intervening word consists of a bounded margin, one
fixed-length trap, and its compensating padding. The initial seed
procedures have a fixed $p$-prefix and the separator $c$, and are
included among the finitely many initial cases.

Choose the entrance bounds in Lemma~\ref{lem:calibration} jointly
over these finite sets. Let $B_0$ bound all accumulated discrepancies
of streams that remain exact, all fixed source delays, and all
differences between raw length and token count in the traps. The
constant $B_0$ may depend on $G$ and $M$ but is chosen independently
of the later calibration lengths.

Append a final homogeneous padding $b^S$ before $z$, where $S$
dominates $B_0$, the last trap length, $Q$, and the fixed delay margin.
Now choose the calibration sizes from right to left. At each stage
choose $N$ so large that its separation scale $N^{2\eta}$ dominates
$B_0$ and the entire raw length of all later stages, traps, padding,
and payload, multiplied by every grammar-dependent constant used in
Lemma~\ref{lem:periodicity}. Apply
Lemma~\ref{lem:calibration} to the already fixed finite prelude set.
Fix a common successful binary reference prefix $X$ for that stage.

These choices have no circular dependence. The finite prelude words
use only the bounded pieces after safe cutoffs, so their lengths do
not contain earlier or later nominal calibration lengths. The
separation estimate is uniform in the remaining suffix. Each stage
can therefore be fixed before any payload bits are selected.

\begin{lemma}[Persistence of exclusion]\label{lem:exclusion}
A stream excluded by a calibration cannot supply a moving endpoint
near the payload at the final query times. It is dead or stationary,
or it remains deep in the homogeneous block of that calibration.
In the last case its position is affine on each outer residue, and
its unread homogeneous length is beyond the linear threshold of
Lemma~\ref{lem:periodicity} for every procedure subsequently used.
\end{lemma}

\begin{proof}
An ahead stream has more available outer steps than the number of
remaining raw positions, after division by the fixed step spacing
$H$ and allowance for all delay margins. Every positive step advances
at least one position. It must therefore fail or become stationary
before the queries. Once a fixed procedure returns zero at a fixed
position, it returns zero there on every further iteration.

A lagging stream advances by the fixed homogeneous step $h$ on its
outer residue. The discrepancy produced at its excluding stage is
larger than all later raw lengths, clock corrections and query
widths by the right-to-left choice of scales. Thus its unread
homogeneous length stays above any prescribed grammar multiple of
the remaining suffix length throughout the expanded query interval.
Choose that multiple to include the constants of
Lemma~\ref{lem:periodicity} for the complete finite procedure list.
\end{proof}

\subsection{The number of layouts}

A \emph{layout} specifies the raw placement of every signal and
marker. Signal values are not part of the layout.

\begin{lemma}\label{lem:layouts}
The number of possible layouts is at most
\begin{equation}\label{eq:layouts}
 K=(H+1)^P.
\end{equation}
The layout of a mode is independent of $z$. Moreover, for any stream
$i$, two modes with equal coordinates other than $i$ and equal full
layout have identical potential trajectories, at the same outer
times, after their last $i$-owned signal, whenever their informative
trajectories reach all those signals.
\end{lemma}

\begin{proof}
At the first signal of group $i$, its stream has one of $H$ incoming
homogeneous phases, or it uses the excluded fallback. Fix this
choice. The first marker placement is now determined. At the common
cutoff from Lemma~\ref{lem:blind}, the remaining raw word is identical
for the two values of the signal. The local process in the next
fixed calibration, its classification, and its next homogeneous
phase are consequently independent of the signal just hidden.
These are properties of the local suffix and the fixed procedure,
independent of the absolute outer time. If the stream becomes
excluded, the remaining placements in that group use the fixed
fallback. Induction over its $m$ signals shows that its whole group's
layout is determined by its incoming phase or fallback.

Different earlier groups can change a later group's incoming phase.
There are nevertheless at most $H+1$ choices per group, giving
\eqref{eq:layouts}. The classification uses the fixed reference
prefixes and uniform finite-tail estimates, so it is independent of
the arbitrary payload.

For the stronger same-time assertion, fix all other mode
coordinates and the complete layout. Before group $i$ the raw inputs
coincide. Endpoint locality gives equal seed positions and equal
outer times up to a safe cutoff before its first signal. An
informative stream cannot have skipped that cutoff in an earlier
ahead jump, by Lemma~\ref{lem:exclusion}. Lemma~\ref{lem:blind}
gives equality of position and time through the first signal.
Repeat this reasoning through all signals of the group. Thereafter
the entire remaining raw suffix is common, since all other digits
and placements agree. The potential trajectories are therefore
identical at the common query times. Actual success flags can still
differ and will be recorded separately.
\end{proof}

Let $U_\theta$ be the resulting prefix, including the final padding
and excluding the payload. Its raw length is independent of $\theta$.
Its number of tokens is
\begin{equation}\label{eq:counts}
 \#\operatorname{tokens}(U_\theta)=K_0-QI(\theta),
\end{equation}
where $K_0$ is the count when every signal is $b$. The compensating
pads make $K_0$ independent of the layout. Every word $U_\theta z$
belongs to $C_J^*$, and all payload letters are singleton tokens.
At the common indices
\begin{equation}\label{eq:queries}
 n=K_0+q,\qquad 1\leq q\leq Q,
\end{equation}
membership of $p^ncU_\theta z$ in $L_r$ reports exactly whether the
$(QI(\theta)+q)$th payload symbol is $a$.

\section{A finite description of the query interval}\label{sec:compression}

The calibration blocks can be far longer than the payload. Encoding
an unrestricted raw position would therefore give an inadequate
bound. We now describe only the numerical information the Boolean
recurrence actually uses.

Include the fixed delay margin of Lemma~\ref{lem:representation} in
the query interval. Its width is $Q+O_G(1)$. Use the beginning of
the payload as the origin for the following coordinates.

\begin{lemma}[Per-mode summary]\label{lem:summary}
For each mode $\theta$ and payload $z$, the recurrence on the query
interval can be simulated from the following data.
\begin{enumerate}
\item A per-mode summary of $O_G(\log\Lambda)$ bits.
\item For each stream that needs near-payload information, a table
of $O_G(Q\log\Lambda)$ bits containing its finite list of map outputs
on the expanded query interval.
\end{enumerate}
A near-payload table for stream $i$ is identical for two modes with
the same other coordinates and the same layout, whenever that table
is needed for both modes.
\end{lemma}

\begin{proof}
By the final padding, any informative moving stream that survived all
calibrations has passed all its own signal cutoffs before the
queries. After its last safe cutoff, only a fixed-length trap lies
before that padding. A positive trajectory has at most that many
strict advances before entering or passing the padding. A zero step
or a failure makes it stationary or dead. The choice of $S$ allows
all fixed source delays as well. Lemma~\ref{lem:layouts} therefore
gives the final sharing assertion for any near-payload data.

Consider the other data. A lagging stream excluded earlier remains
at a position whose unread suffix has form $b^tv$, with
$t>d(|v|+1)$ for all needed maps. On each sufficiently refined outer
residue, its source position is affine. Lemma~\ref{lem:periodicity}
makes each map output either failure, a fixed short increment from
that source, or a fixed endpoint relative to $v$. Thus the numerical
outputs are constants or affine functions of outer time, with slopes
in a finite grammar-dependent set. A stationary source gives fixed
outputs or failure. An ahead source is already stationary or dead.

A surviving moving source in the final padding is treated similarly
while it is farther than the linear periodicity threshold from the
payload. If it approaches that threshold by bounded homogeneous
steps during the query interval, its entire relevant bounded-step
trajectory lies within $C\Lambda$ positions of the payload for a
constant $C=C(G)$. A homogeneous procedure without a finite positive
step can make one first jump to that region or later. This needs
only one split time and a bounded number of extra descriptors.
All later endpoints stay in the region, since the maps are extensive.

Record near-payload map outputs directly in this common interval of
length $O_G(\Lambda)$, using $O_G(\log\Lambda)$ bits each. Describe
all remaining outputs by a fixed finite family of constants and
affine functions on outer residues, possibly before and after a
split time. Their absolute intercepts need not be recorded. The
decoder needs precisely the following comparisons.
\begin{enumerate}
\item Two near values are compared by their recorded coordinates.
\item A descriptor that can enter the near interval during the
query window has starting value $O_G(\Lambda)$, because its slope
is bounded and the window has width $O(Q)$. Record that value and
compute its later values. A descriptor that never enters the near
interval cannot equal a near value.
\item For every pair of descriptors, record their equality pattern
on the query window, including the finite time shifts used by the
recurrence. Equal slopes give equality everywhere or nowhere on
their common support. Unequal slopes permit equality at at most
one time, which is recorded relative to the window.
\end{enumerate}
Include the final endpoint as a descriptor. There are only
grammar-boundedly many maps, residues, time shifts, supports and
pairs. The descriptor labels, their equality information, possible
split times, and the initial Boolean memory therefore require only
$O_G(\log\Lambda)$ bits per mode.

Lemma~\ref{lem:representation} uses no arithmetic on remote values
other than the stated equality tests, and generates no new query
address from them. Its update can consequently be simulated from
this data. Guard failures are handled by the mode's own Boolean
flags, so no assumption that different modes have the same actual
success flags has been made.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The upper bound is Lemma~\ref{lem:code}. For the lower bound, fix the
alleged grammar $G$ and the constants $P,H,K$ above. We show that
the query answers would give an injective encoding of all
$\Lambda$-bit payloads into fewer than $\Lambda$ bits.

Use every layout in the encoding. For each
of the $M^P$ modes record its summary from
Lemma~\ref{lem:summary}. For each layout, stream $i$, and tuple of
the other $P-1$ mode coordinates, store the near-payload table once
whenever one is needed. The sharing assertion makes one table
sufficient for all relevant modes in that group. Use a fixed-size
placeholder when no table is needed. Category flags in each mode's
summary specify which tables its simulation uses.

There are at most $KP M^{P-1}$ such tables. The total encoded length
is therefore
\begin{equation}\label{eq:encoding}
 O_G\!\left(M^P\log\Lambda
       +KP M^{P-1}Q\log\Lambda\right).
\end{equation}
The grammar, chosen layouts, and calibration words are fixed for
this encoding and do not depend on $z$. Hardwire them in the decoder.
There is no effectiveness or time requirement on choosing these
finite parameters.

The decoder runs the finite recurrence for every mode at the common
indices~\eqref{eq:queries}. Equations~\eqref{eq:counts}
and~\eqref{eq:queries} recover every one of the $M^P$ payload blocks.
Thus the encoding is injective on all $2^\Lambda$ payloads.

Since $Q=M^2$ and $\log\Lambda=(P+2)\log M$, dividing
\eqref{eq:encoding} by $\Lambda=M^P Q$ gives
\[
 O_G\!\left(\frac{\log M}{M^2}
       +\frac{KP\log M}{M}\right)\longrightarrow0.
\]
For sufficiently large $M$, a fixed-length padded version of the
encoding is strictly shorter than $\Lambda$. The pigeonhole
principle gives a contradiction.

Finally, ordinary $\mathrm{LL}(k)$ grammars belong to the Boolean
family by using only positive single-conjunct rules. If the Boolean
families stabilized at $k_0$, the language supplied by the theorem
with $r=k_0$ would belong to $\BoolLL(k_0)$, contradicting the lower
bound. This proves nonstabilization.
\end{proof}

\section{Scope and relation to earlier results}\label{sec:scope}

The constructed language uses a fixed alphabet and is ordinary
context-free. Its definition depends on $r$, while the large input
parameters in the lower bound depend on the hypothetical competing
grammar. This order of quantifiers is essential. The proof excludes
every such grammar for one fixed $L_r$.

Okhotin's expressive-power work establishes unary regularity and
restrictions on long homogeneous suffixes for Boolean predictive
languages \cite{Okhotin2011}. The present argument uses operational
returns on a homogeneous prefix, followed by several independently
controlled changes of token count. The finite Boolean recurrence
allows guards to retain arbitrary earlier success information while
constraining how new numerical endpoints are obtained.

The linear-conjunctive collapse of
Olkhovsky and Okhotin~\cite{OlkhovskyOkhotin2021} permits at most one
nonterminal per conjunct. The production $B\to pBT$ in the witness
uses two. The higher-level grammar can therefore process a sequence
of variable-length tokens without lying in that restricted family.

The short definition accompanying the original problem states a
pathwise rule-uniqueness condition. It does not repeat the positivity
and non-left-recursion assumptions used by the recursive-descent
construction. Our theorem concerns the model in Section~\ref{sec:model}.
These premises cannot be discarded from our statement: a purely negative
rule has no positive endpoint for the parser to return, and a
non-consuming recursion can prevent termination despite rule uniqueness.
Thus the theorem does not address arbitrary Boolean grammars satisfying
only the short pathwise predicate. Appendix~\ref{app:tables} shows that
path-dependent and uniform tables give the same language families when
the stated parser premises are retained.

\appendix
\section{Path-dependent and uniform tables}\label{app:tables}

The original statement permits a rule uniqueness condition at each
fixed signed path. For completeness, we give the finite annotation
that converts it to one uniform table.

\begin{proposition}\label{prop:tables}
Suppose a strongly non-left-recursive Boolean grammar of the
form~\eqref{eq:rule} satisfies the $k$-lookahead uniqueness condition
at each fixed signed path from its start. It has an equivalent
grammar with a uniform predictive $k$-table. The construction
preserves the number of nonterminals per conjunct.
\end{proposition}

\begin{proof}
For a syntactic word $\eta$, put
$F(\eta)=\First_k(L_G(\eta))$. For finite sets
$X,Y\subseteq\Sigma^{\leq k}$, define
\[
 X\odot Y=\{\First_k(xy):x\in X,\ y\in Y\}.
\]
Truncation respects concatenation, so this operation gives the
truncated follower language of a concatenated tail, including short
end-of-input words.

Make a copy $A_F$ of each old nonterminal for each possible finite
set $F\subseteq\Sigma^{\leq k}$. The start symbol is
$S_{\{\eps\}}$. Copy every old rule for each $A_F$. In a signed
occurrence of $B$ with remaining local suffix $\delta$, replace that
occurrence by $B_{F(\delta)\odot F}$. Retain terminals and signs.

The candidate languages $L(A_F)=L_G(A)$ satisfy all copied equations.
Projection of positive derivation trees shows that a nullable prefix
in the new positive transform projects to a nullable prefix in the
old one. Every new signed zero-consumption cycle would therefore
project to an old such cycle. Strong non-left-recursion and the
corresponding uniqueness of the equations give the asserted
candidate languages as the actual languages of the copies.

Along every new signed path, the truncated language of its right
tail is exactly the tag on the current nonterminal. This follows
by induction from the start tag and the update
$F(\delta)\odot F$. All occurrences of a fixed $A_F$ thus have the
same relevant follower-key set. If two of its copied rules required
the same lookahead entry, their original rules would both require
that entry at any one projected occurrence with this tail tag.
This contradicts the assumed pathwise uniqueness. Unreachable
copies impose no constraint. A uniform deterministic table follows.

The reverse implication is immediate, and each copied conjunct
retains the old number of nonterminal occurrences.
\end{proof}

\begingroup
\raggedright

\endgroup
\end{document}